\documentclass[a4paper, 10pt, reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\supp}{supp}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathsf D}
\newcommand{\Lset}{\mathsf L}

\begin{document}

\title[The catenary degree of elementary $3$-groups]{The catenary degree of elementary $3$-groups}
\author{Wenkai Yang}
\address{Center for Combinatorics\\ Nankai University\\ Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\renewcommand{\keywordsname}{Keywords}
\date{}

\begin{abstract}
Let $H$ be a Krull monoid with finite class group $G$ and suppose that each class contains a prime divisor.
In 2011, Geroldinger, Grynkiewicz, and Schmid introduced an auxiliary invariant to study the catenary degree of $H$.
It is defined in terms of length sets of products of two irreducibles.
If $G$ is an elementary $3$-group, the catenary degree is known to be three in rank two and four in rank three.
In the present paper we show that, if $G$ is an elementary $3$-group of rank $r\ge2$, then the catenary degree of $H$ equals $r+1$ and its set of distances equals $[1,r-1]$.
Our proof is based on the study of factorizations of products of two minimal zero-sum sequences over $G$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $H$ be a Krull monoid with finite class group $G$ of order at least three and suppose that each class contains a prime divisor.
Every nonunit $a\in H$ has a factorization into irreducibles, and its \emph{length set} is $\Lset(a)=\{k\in\mathbb N\colon a\ \text{is a product of $k$ irreducibles}\}$.
For a unit $a\in H$ we set $\Lset(a)=\{0\}$.
All length sets are finite.
The \emph{set of distances} $\Delta(H)$ consists of all differences between successive elements of length sets of $H$.
Geroldinger and Yuan \cite{Ge-Yu12a} proved that $\Delta(H)$ is an interval.
The \emph{catenary degree} $\mathsf c(H)$ is the smallest nonnegative integer $N$ with the following property.
For every $a\in H$, any two factorizations $z,z'$ of $a$ can be concatenated by a chain $z=z_0,\ldots,z_k=z'$ of factorizations of $a$ such that, for each $i\in[1,k]$, $z_i$ is obtained from $z_{i-1}$ by replacing at most $N$ irreducibles by at most $N$ irreducibles.
Factorizations are considered up to order and associates.

It is well known that the system of length sets $\mathcal L(H)=\{\Lset(a)\colon a\in H\}$ coincides with that of the monoid $\B(G)$ of zero-sum sequences over $G$.
The same holds for the catenary degree, since $|G|\ge3$ (see \cite[Lemmas~3.2 and~3.3, Corollary~5.1]{Ge-Gr-Sc11a}).
We use the abbreviations $\mathcal L(G)=\mathcal L(\B(G))$, $\Delta(G)=\Delta(\B(G))$, and $\mathsf c(G)=\mathsf c(\B(G))$.
In order to study the catenary degree of Krull monoids, Geroldinger, Grynkiewicz, and Schmid \cite{Ge-Gr-Sc11a} introduced the auxiliary invariant
\[
 \daleth(G)=\max\big\{\min(L\setminus\{2\})\colon 2\in L\in\mathcal L(G)\big\} \,,
\]
with the convention that $\min\emptyset=0$.
The irreducible elements of $\B(G)$ are precisely the minimal zero-sum sequences over $G$.
Thus $\daleth(G)$ is determined by the length sets of products of two minimal zero-sum sequences.

Suppose that $G=C_{n_1}\oplus\ldots\oplus C_{n_r}$ with $1<n_1\mid\ldots\mid n_r$.
By \cite[Proposition~4.1, Part~3]{Ge-Gr-Sc11a}, we have
\[
 \max\Big\{n_r,1+\sum_{i=1}^r\lfloor n_i/2\rfloor\Big\}\le\daleth(G) \,.
\]
If the Davenport constant $\D(G)$ equals $1+\sum_{i=1}^r(n_i-1)$, then $\daleth(G)=2+\max\Delta(G)=\mathsf c(G)$ by \cite[Corollary~4.1 and Part~1 of the subsequent remark]{Ge-Gr-Sc11a}.
Schmid \cite[Problem~5.7 of the preprint arXiv:1511.08080]{Sc16a} asked whether $2+\max\Delta(G)$ is always equal to $\max\{n_r,1+\sum_{i=1}^r\lfloor n_i/2\rfloor\}$.
For $G=C_4^3$, Geroldinger, Lin, and Yang \cite[Theorem~4.2]{Ge-Li-Ya26a} obtained $\daleth(G)=2+\max\Delta(G)=\mathsf c(G)=7$.
For an elementary $3$-group of rank $r\ge2$ we have $\D(G)=2r+1$, whence this special case of Schmid's problem is equivalent to the following conjecture stated by Geroldinger \cite[p.~16]{Ge25a}.

\begin{conjecture}\label{conj:ternary}
For every $r\ge2$, we have $\daleth(C_3^r)=r+1$.
\end{conjecture}

The conjecture holds for $r=2$ by \cite[Corollary~6.4.9]{Ge-HK06a} and for $r=3$ by \cite[Proposition~5.1]{Ge-Gr-Sc11a}.
For $r\ge4$, the group $C_3^r$ is noncyclic and has odd order.
Hence the characterizations of the groups with $\mathsf c(G)=\D(G)$ and those with $\mathsf c(G)=\D(G)-1$ (see \cite[Theorem~6.4.7]{Ge-HK06a} and \cite[Theorems~A and~1.1]{Ge-Zh15a}) yield
\[
 r+1\le\daleth(C_3^r)=\mathsf c(C_3^r)\le\D(C_3^r)-2=2r-1 \,.
\]
For $r\ge15$, the general estimate of Geroldinger, Grynkiewicz, and Schmid \cite[Theorem~5.1]{Ge-Gr-Sc11a} yields $\daleth(C_3^r)\le\big\lfloor\frac{(4+\log_2 3)r+3}{3}\big\rfloor<2r-1$.
We show that the lower bound $r+1$ is attained for every $r\ge2$, thus confirming Conjecture~\ref{conj:ternary}.

\begin{theorem}\label{thm:main}
Let $G=C_3^r$ with $r\ge2$.
Then
\[
 \daleth(G)=2+\max\Delta(G)=\mathsf c(G)=r+1 \quad\text{and}\quad \Delta(G)=[1,r-1] \,.
\]
In particular, if $H$ is a Krull monoid with class group $G$ and every class contains a prime divisor, then $\mathsf c(H)=r+1$ and $\Delta(H)=[1,r-1]$.
\end{theorem}

We recall the construction in \cite[Proof of Proposition~4.1]{Ge-Gr-Sc11a} for $G=C_3^r$.
It yields both the lower bound for $\daleth(G)$ and the inclusion $[1,r-1]\subseteq\Delta(G)$.
Let $(e_1,\ldots,e_r)$ be a basis of $G$ and, for $s\in[2,r]$, let $e_0=-\sum_{i=1}^s e_i$ and $S_s=e_0\cdot \ldots \cdot e_s$.
In every relation $\sum_{i=0}^s a_ie_i=0$ with $a_0,\ldots,a_s\in\mathbb F_3$ we have $a_0=\ldots=a_s$.
Hence $S_s$ is a minimal zero-sum sequence.
If a minimal zero-sum subsequence of $S_s(-S_s)$ contains no opposite pair $e_i(-e_i)$, then the corresponding relation has entries $a_i\in\{0,1,-1\}$ according as neither element, $e_i$, or $-e_i$ belongs to the subsequence.
Thus the subsequence is $S_s$ or $-S_s$, whence $\Lset(S_s(-S_s))=\{2,s+1\}$ and $s-1\in\Delta(G)$.

It remains to show that if $S$ is a product of two minimal zero-sum sequences over $G$ and $\Lset(S)\ne\{2\}$, then $\Lset(S)\cap[3,r+1]\ne\emptyset$.
In Section~\ref{sec:proof} we show that a counterexample would have a factorization $S=UV$ with $|U|=\D(G)$ and $|V|\ge\D(G)-2$.
For every $y\mid V$ we then study the subsequences of $U$ with sum $y$ or $-y$.

\section{Background on factorization theory and zero-sum theory}\label{sec:notation-main}

We denote by $\N$ the set of positive integers.
For $a,b\in\Z$, let $[a,b]=\{x\in\Z\colon a\le x\le b\}$.
Whenever convenient, we use the vector space structure of elementary $3$-groups over the field $\mathbb F_3$ with three elements.

Let $G$ be an additive, finite abelian group.
The elements of the free abelian monoid $\F(G)$ with basis $G$ are called \emph{sequences} over $G$, and $1$ denotes the sequence with no terms.
If
\[
 S=g_1\cdot \ldots \cdot g_\ell=\prod_{g\in G}g^{\mathsf v_g(S)}\in\F(G) \,,
\]
then $\mathsf v_g(S)$ is the \emph{multiplicity} of $g$ in $S$, $|S|=\ell$ is the \emph{length} of $S$, $\supp(S)=\{g\in G\colon\mathsf v_g(S)>0\}$ is the \emph{support} of $S$, and $\sigma(S)=g_1+\ldots+g_\ell$ is the \emph{sum} of $S$.
For a subsequence $T\mid S$, we denote by $ST^{-1}$ the complementary subsequence.
Subsequences are counted according to their positions in $S$.
In particular, equal elements in distinct positions may belong to disjoint subsequences.
For a map $\varphi$ from $G$ to an abelian group, we set $\varphi(S)=\varphi(g_1)\cdot \ldots \cdot\varphi(g_\ell)$ and, in particular, $-S=(-g_1)\cdot \ldots \cdot(-g_\ell)$.

The sequence $S$ is said to be \emph{zero-sum free} if $\sigma(T)\ne0$ for all $1\ne T\mid S$.
The \emph{monoid of zero-sum sequences} over $G$ is $\B(G)=\{S\in\F(G)\colon\sigma(S)=0\}$.
Its irreducible elements are the \emph{minimal zero-sum sequences}, that is, the nontrivial zero-sum sequences all of whose proper subsequences are zero-sum free.
We denote by $\A(G)$ the set of all these sequences and by $\D(G)=\max\{|U|\colon U\in\A(G)\}$ the \emph{Davenport constant} of $G$.
In particular, for $1\ne S\in\B(G)$ we have
\[
 \Lset(S)=\{k\in\N\colon S=W_1\cdot \ldots \cdot W_k\ \text{with}\ W_1,\ldots,W_k\in\A(G)\} \,.
\]

The value of the Davenport constant is well known for $p$-groups (see \cite[Theorem~5.5.9]{Ge-HK06a}).
For elementary $3$-groups it also follows from the polynomial argument used to prove the following congruences.

\begin{lemma}\label{lem:sign}
Let $G=C_3^r$ with $r\in\N$.
Then $\D(G)=2r+1$.
If $U\in\A(G)$ with $|U|=2r+1$, then for every $g\in G$ and every position $i$ of $U$ we have
\[
 \sum_{\substack{T\mid U\\ \sigma(T)=g}}(-1)^{|T|}\equiv0\pmod3
 \quad\text{and}\quad
 \sum_{\substack{T\mid U\\ \sigma(T)=g\\ i\notin T}}(-1)^{|T|}\equiv1\pmod3 \,,
\]
where $i\notin T$ means that the position $i$ does not belong to $T$.
\end{lemma}
\begin{proof}
Let $(e_1,\ldots,e_r)$ be a basis of $G$, $S=g_1\cdot \ldots \cdot g_\ell\in\F(G)$, $g_i=\sum_{j=1}^r a_{ji}e_j$ for $i\in[1,\ell]$, and $g=\sum_{j=1}^r b_je_j$.
On $\{0,1\}^\ell$ the polynomial
\[
 F_g=\prod_{j=1}^r\bigg(1-\Big(\sum_{i=1}^\ell a_{ji}X_i-b_j\Big)^2\bigg)\in\mathbb F_3[X_1,\ldots,X_\ell]
\]
has value one if $\sum_{i=1}^\ell X_ig_i=g$ and zero otherwise.
In the alternating sum $\sum_{x\in\{0,1\}^\ell}(-1)^{x_1+\ldots+x_\ell}F_g(x)$ every monomial in fewer than $\ell$ variables contributes zero, by summation over a missing variable.
Thus the sum vanishes for $\ell>2r$ and is independent of $g$ for $\ell=2r$, since the homogeneous part of degree $2r$ is independent of $g$.

If $S$ is zero-sum free, the sum for $g=0$ equals one, whence $|S|\le2r$.
Thus $\D(G)\le2r+1$, since every proper subsequence of a minimal zero-sum sequence is zero-sum free.
Conversely, $e_1^2\cdot \ldots \cdot e_r^2(e_1+\ldots+e_r)\in\A(G)$, since every nontrivial zero-sum subsequence must contain the last element and hence both positions of each $e_j$ among the first $2r$ positions.
The two congruences follow on setting $S=U$ and $S=Ug_i^{-1}$, where $g_i$ is the element at position $i$ of $U$ and $Ug_i^{-1}$ is zero-sum free.
\end{proof}

We recall the relation between the catenary degree and the maximum of the set of distances in the special case needed here.

\begin{lemma}\label{lem:transfer}
Let $G=C_3^r$ with $r\ge2$ and let $H$ be a Krull monoid with class group $G$ such that every class contains a prime divisor.
Then $\mathcal L(H)=\mathcal L(G)$ and
\[
 \daleth(G)=2+\max\Delta(G)=\mathsf c(G)=\mathsf c(H) \,.
\]
\end{lemma}
\begin{proof}
By \cite[Lemmas~3.2 and~3.3]{Ge-Gr-Sc11a}, there is a transfer homomorphism from $H$ to $\B(G)$ preserving length sets, whence $\mathcal L(H)=\mathcal L(G)$.
The inclusion $\B(G)\hookrightarrow\F(G)$ is a divisor theory.
Divisibility of zero-sum sequences is the same in both monoids.
Moreover, the one-term sequence $0$ belongs to $\B(G)$ and $g=\gcd(g^3,g(-g))$ for every $0\ne g\in G$.
The sum map from the quotient group of $\F(G)$ onto $G$ has kernel the quotient group of $\B(G)$, since $\sigma(S)=\sigma(T)$ implies $ST^{-1}=(S(-T))(T(-T))^{-1}$ for $S,T\in\F(G)$.
Thus the class group is $G$ and every class contains a prime divisor.
By Lemma~\ref{lem:sign} we have $\lfloor\D(G)/2+1\rfloor=r+1=\max\{3,1+r\}$.
Thus \cite[Corollary~4.1]{Ge-Gr-Sc11a}, applied to $H$ and to $\B(G)$, yields the assertion.
\end{proof}

In the proof of Theorem~\ref{thm:main} three partitions of the positions of a sequence will be considered.
The following estimate is formulated for families of sets in which every element belongs to at most three sets.

\begin{lemma}\label{lem:weight}
Let $A_1,\ldots,A_b$ be subsets of an $n$-element set, with repetitions allowed, and suppose that every element belongs to at most three of the sets.
Let $w_1,\ldots,w_b\ge2$ be their weights and let $K\ge5$ be such that
\[
 \sum_{i\in I}w_i\ge K\qquad\text{whenever}\quad I\subseteq[1,b]\quad\text{and}\quad
 \Big|\bigcup_{i\in I}A_i\Big|<|I| \,.
\]
Let $e=2b-3n$, $s=|\{i\in[1,b]\colon |A_i|=1\}|$, $w=\sum_{i=1}^b w_i$, and $w'=\sum_{|A_i|=1}w_i$.
Then
\[
 w+w'\ge\frac K2(e+s) \,.
\]
If $K\ge12$ and $e>0$, then $w+w'> b-s+(K/2-3)(e+s)$.
\end{lemma}
\begin{proof}
We first show that
\begin{equation}\label{eq:weight}
 w\ge Ke/2 \quad\text{and, if } K\ge12 \text{ and } e>0,\quad w>b+(K/2-3)e \,.
\end{equation}
We proceed by induction on $b$, the assertion being clear for $b=0$.
If some $A_i$ is empty, then $w_i\ge K$.
On removing $A_i$, the integer $e$ decreases by two, whence the first inequality follows by induction.
For $K\ge12$ and $e>0$, we have $w-w_i\ge b-1+(K/2-3)(e-2)$ by induction if $e>2$ and by $w-w_i\ge2(b-1)$ otherwise.
Since $K>1+2(K/2-3)$, the second inequality follows.

Suppose that all sets are nonempty.
Then $2b-s\le\sum_{i=1}^b|A_i|\le3n$, whence $s\ge e$.
If $A_i=\{x\}$ has weight $c$, we remove $A_i$ and, in every other set containing $x$, we remove $x$ and increase the weight by $c$.
There are at most two such sets.
On the remaining $n-1$ elements we thus have $b-1$ sets of total weight at most $w+c$, and $e$ increases by one.
The hypothesis on the weights is preserved.
Let $I\subseteq[1,b]\setminus\{i\}$ be such that $\big|\bigcup_{j\in I}(A_j\setminus\{x\})\big|<|I|$.
If $x\notin\bigcup_{j\in I}A_j$, neither the sets indexed by $I$ nor their weights have changed.
Otherwise $\big|\bigcup_{j\in I\cup\{i\}}A_j\big|=1+\big|\bigcup_{j\in I}(A_j\setminus\{x\})\big|<|I|+1$.
Since at least one weight was increased by $c=w_i$, the total weight of the new sets indexed by $I$ is at least $\sum_{j\in I\cup\{i\}}w_j\ge K$.

If some singleton has weight $c<K/2$, then $w+c\ge K(e+1)/2$ by induction.
Otherwise $w\ge Ks/2\ge Ke/2$.
For the second inequality in \eqref{eq:weight}, let $K\ge12$, $e>0$, and $\beta=K/2-3\ge3$.
If $b<3e$, then $w\ge Ke/2>b+\beta e$.
If $b\ge3e$ and some singleton has weight $c\le\beta-1$, then $w+c>b-1+\beta(e+1)$ by induction.
In the remaining case $s\ge e>0$ and every singleton has weight greater than $\beta-1$, whence
\[
 w>2b+(\beta-3)s\ge2b+(\beta-3)e\ge b+\beta e \,.
\]
This proves \eqref{eq:weight}.

For each $x$ with $A_i=\{x\}$ for some $i$, we mark one such set of minimum weight.
Let $\ell$ be the number of marked sets and $p$ their total weight.
We perform the reduction at the $\ell$ marked sets in succession, since none of them is changed by the reduction at another one.
The new parameters are $b-\ell,n-\ell,e+\ell$ and the new total weight is at most $w+p$.
Every unmarked singleton has weight at least $K/2$, since together with the marked singleton at the same element it has weight at least $K$.
Thus $w'-p\ge K(s-\ell)/2$, and \eqref{eq:weight} yields $w+w'\ge K(e+s)/2$.
For $K\ge12$ and $e>0$ we obtain
\[
 w+w'>b-\ell+\beta(e+\ell)+K(s-\ell)/2=b-s+\beta(e+s)+4(s-\ell) \,.
\]
\end{proof}

For the application of Theorem~\ref{thm:main} to rings of invariants we recall two results of Domokos on the catenary degree.
For a subset $G_0$ of a finite abelian group $G$, let $\B(G_0)$ denote the monoid of zero-sum sequences over $G_0$.

\begin{lemma}\label{lem:relations}
Let $g_1,\ldots,g_n$ be elements of a finite abelian group $G$, let $G_0=\{g_1,\ldots,g_n\}$, and let $H$ be the multiplicative monoid of all monomials $x_1^{a_1}\cdot \ldots \cdot x_n^{a_n}$ with $\sum_{i=1}^n a_i g_i=0$.
Then $\mathsf c(H)\le\max\{2,\mathsf c(\B(G_0))\}$.
Let $m_1,\ldots,m_s$ be the irreducible elements of $H$.
The kernel of the $\mathbb C$-algebra homomorphism $\mathbb C[Y_1,\ldots,Y_s]\to\mathbb C[H]$, $Y_i\mapsto m_i$, is generated by binomials of total degree at most $\mathsf c(H)$, where $\deg Y_i=1$ for all $i\in[1,s]$.
\end{lemma}
\begin{proof}
The map $x_1^{a_1}\cdot \ldots \cdot x_n^{a_n}\mapsto (a_1,\ldots,a_n)$ identifies $H$ with the reduced affine monoid associated with the tuple $(g_1,\ldots,g_n)$ in \cite{Do20a}.
If $g_i=0$, then $x_i$ is prime in $H$ and the one-term sequence $0$ is prime in $\B(G_0)$.
Every prime has the same multiplicity in all factorizations of an element, whence removing the zeros from the tuple changes neither catenary degree.
If all $g_i$ are zero, both monoids are factorial.
Otherwise the inequality follows from \cite[Corollary~3]{Do20a} applied to the tuple of nonzero elements, with repetitions allowed.
If $H$ is not factorial, the assertion on the kernel follows from \cite[Corollary~1]{Do20a}.
If $H$ is factorial, the kernel is zero.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $G=C_3^r$ with $r\ge2$.
In view of Lemma~\ref{lem:transfer} and the construction in Section~\ref{sec:intro}, it suffices to show that $\daleth(G)\le r+1$.
Assume to the contrary that there is an $S\in\B(G)$ with
\begin{equation}\label{eq:bad-product}
 2\in\Lset(S)\quad\text{and}\quad k=\min\big(\Lset(S)\setminus\{2\}\big)\ge r+2 \,.
\end{equation}
Let $S=UV$ with $U,V\in\A(G)$ such that $u=|U|$ is maximal among all factorizations of $S$ of length two, and let $v=|V|$.
In every factorization of $UV$ of length at least three, each factor contains elements from both $U$ and $V$.
If a factor divides $U$, it equals $U$, contrary to the minimality of $V$.
Interchanging $U$ and $V$ excludes a factor dividing $V$.
Thus
\[
 k\le v\le u\le\D(G)=2r+1\le2k-3\quad\text{and}\quad 0\notin\supp(UV) \,.
\]

We first consider factorizations of length two obtained by interchanging subsequences of $U$ and $V$.
If $1\ne D\mid U$ and $1\ne T\mid V$ with $\sigma(D)=\sigma(T)$ and $|D|+|T|<k$, then
\begin{equation}\label{eq:exchange}
 UD^{-1}T,\ VT^{-1}D\in\A(G)\qquad\text{and}\qquad 0\le|D|-|T|\le u-v \,.
\end{equation}
Since $UD^{-1}$ is zero-sum free, every factor of $UD^{-1}T$ contains a position of $T$.
Hence $\max\Lset(UD^{-1}T)\le|T|$ and similarly $\max\Lset(VT^{-1}D)\le|D|$.
Multiplying a factorization of $UD^{-1}T$ and one of $VT^{-1}D$, we obtain a factorization of $S$ of length at most $|D|+|T|<k$.
Hence both sequences are minimal zero-sum by \eqref{eq:bad-product}.
The inequalities follow by the maximality of $u$.
More generally, if $D_1\cdot \ldots \cdot D_\ell\mid U$ and $T_1\cdot \ldots \cdot T_\ell\mid V$ with each pair $D_i,T_i$ satisfying the same hypotheses, then
\begin{equation}\label{eq:successive}
 \sum_{i=1}^\ell (|D_i|-|T_i|)\le u-v \,.
\end{equation}
After interchanging $D_1$ and $T_1$, the other prescribed positions are unchanged.
Since the argument for minimality is independent of the maximality of $u$, the pairs $D_i,T_i$ can be interchanged successively.
The second factor finally has length $v+\sum_{i=1}^\ell(|D_i|-|T_i|)\le u$.

We next associate with every factorization $UV=W_1\cdot \ldots \cdot W_h$ of length $h\ge3$ decompositions
\begin{equation}\label{eq:parts}
 U=X_1X_2X_3\,,\quad V=Y_1Y_2Y_3\,,\quad
 \sigma(X_i)=-\sigma(Y_j)\quad\text{for all } i,j\in[1,3] \,,
\end{equation}
where all six subsequences are nontrivial and each $X_iY_i$ is a product of some of the $W_\nu$.
Let $W_\nu=A_\nu B_\nu$ with $U=A_1\cdot \ldots \cdot A_h$ and $V=B_1\cdot \ldots \cdot B_h$, and let $g_\nu=\sigma(A_\nu)=-\sigma(B_\nu)$ for $\nu\in[1,h]$.
Then $g_1\cdot \ldots \cdot g_h\in\A(G)$, since a nontrivial proper zero-sum subsequence would yield one of $U$ by multiplying the corresponding $A_\nu$.
The space of relations on $g_1,\ldots,g_h$ over $\mathbb F_3$ has dimension at least $h-r\ge2$ and contains the constant vectors.
Let $\sum_{\nu=1}^h a_\nu g_\nu=0$ be a nonconstant relation and let $I_1,I_2,I_3$ be the index sets for $a_\nu=1,-1,0$ in this order.
Then $\sum_{\nu\in I_1}g_\nu=\sum_{\nu\in I_2}g_\nu=g$, say, and $\sum_{\nu\in I_3}g_\nu=-2g=g$.
If one $I_i$ were empty, the other two would be nonempty and have sum zero, a contradiction.
Thus $X_i=\prod_{\nu\in I_i}A_\nu$ and $Y_i=\prod_{\nu\in I_i}B_\nu$ satisfy \eqref{eq:parts}.

For arbitrary decompositions as in \eqref{eq:parts} with nontrivial parts, let $m_{ij}$ be the length of a factorization of $X_iY_j$ for all $i,j\in[1,3]$.
We regard the nine factorizations as the entries of a $3$ by $3$ array.
In each entry $(i,j)$ we distribute the positions of $X_iY_j$ among the factors according to the multiplicities of their elements.
Thus each factor has the form $AB$ with $A\mid X_i$ and $B\mid Y_j$.
Both $A$ and $B$ are nontrivial since $X_i$ and $Y_j$ are zero-sum free.
Identifying subsequences with sets of positions, we obtain in each entry $(i,j)$ a partition of $X_i$ into the parts $A$ and a partition of $Y_j$ into the parts $B$.
For every permutation $\pi$ of $[1,3]$, the product of the three factorizations in entries $(i,\pi(i))$ is a factorization of $S$ of length $\sum_i m_{i,\pi(i)}\ge k$.
In particular, if the diagonal has length $h=\sum_i m_{ii}$, then the two $3$-cycles yield
\begin{equation}\label{eq:total}
 \sum_{i,j}m_{ij}\ge h+2k\ge3k \,.
\end{equation}

\begin{lemma}\label{lem:row}
Let $i\in[1,3]$ and assign to each set $A$ in row $i$ the weight $1+|B|$, where $AB$ is the corresponding factor.
Every family of these sets having more members than positions in its union has total weight at least $k+1$.
\end{lemma}
\begin{proof}
Assume to the contrary that such a family has total weight at most $k$, and let the number $b$ of its members be minimal.
Every position in the union belongs to at most three members, one in each column.
If a position belonged to just one member, removing that member would decrease the size of the union by at least one, contrary to the minimality of $b$.
Hence each position belongs to two or three members.
Let $D\mid X_i$ consist of the positions belonging to two members and let $T$ be the product of the parts $B$ of all $b$ factors.
Since the $B$ in a row form a partition of $V$, we have $T\mid V$ and $b\le|T|\le k-b<v$.
Summing the relations $\sigma(A)+\sigma(B)=0$ we obtain $\sigma(T)=-2\sigma(D)=\sigma(D)$.
Thus $D\ne1$ by the minimality of $V$, and $|D|<b\le|T|$.
Since $|D|+|T|<b+|T|\le k$, this contradicts \eqref{eq:exchange}.
\end{proof}

\begin{lemma}\label{lem:lengths}
We have $k=r+2$, $\Lset(UV)=\{2,k\}$, and $u=2r+1$.
Let the decompositions in \eqref{eq:parts} with nontrivial parts and the factorizations of the nine products $X_iY_j$ be arbitrary.
For every row $i$ the number $b_i=\sum_jm_{ij}$ of factors and the number $s_i$ of those with $|A|=1$ satisfy
\begin{equation}\label{eq:row}
 2b_i=3(|X_i|+1)\,,\qquad
 \sum_{\substack{AB\ \text{in row }i\\ |A|\ge3}}(|A|-2)=s_i-3\le2 \,.
\end{equation}
In particular, $|X_i|$ is odd and $|A|\le4$ for every factor $AB$.
\end{lemma}
\begin{proof}
We first show that $e_i=2b_i-3|X_i|\le3$.
In row $i$ every position of $X_i$ belongs to precisely three of the sets $A$, and the sum of their weights is $w=b_i+v$.
Thus $3|X_i|=\sum|A|\ge2b_i-s_i$, whence $s_i\ge e_i$.
The total weight $w'$ of the singletons satisfies $w'\le w-2(b_i-s_i)$.
By Lemmas~\ref{lem:weight} and~\ref{lem:row} with $K=k+1$ we obtain
\begin{equation}\label{eq:row-bound}
 (k+1)(e_i+s_i)\le2(w+w')\le4v+4s_i \,.
\end{equation}
It follows that $(2k-2)e_i\le4v\le4(2k-3)$, whence $e_i\le3$.

On the other hand, by \eqref{eq:total},
\[
 9\ge\sum_{i=1}^3 e_i=2\sum_{i,j}m_{ij}-3u\ge6k-3u\ge9 \,.
\]
Thus $e_i=3$ for all $i$, $\sum_{i,j}m_{ij}=3k$, and $u=2k-3=2r+1$.
Since every factorization of length $h\ge3$ can be used on the diagonal, \eqref{eq:total} implies $h=k$.
Finally, \eqref{eq:row-bound} with $e_i=3$ and $v\le2k-3$ yields $(k-3)s_i\le5(k-3)$.
Counting the $3|X_i|$ positions with multiplicity we obtain $\sum_{|A|\ge3}(|A|-2)=s_i-e_i$, proving \eqref{eq:row}.
\end{proof}

By Lemma~\ref{lem:lengths}, $|X_i|$ is odd for every decomposition as in \eqref{eq:parts} with nontrivial parts.
We use this property to estimate $u-v$.

\begin{lemma}\label{lem:gap}
Let $\delta=u-v$.
Then $3^{1+\delta}\le2r+1$ and $\delta\le2$.
In particular, if $\delta=2$, then $r\ge13$.
\end{lemma}
\begin{proof}
We first construct $1+\delta$ relations on the elements of $U$ which are independent modulo the constant vectors.
For this proof we index the rows and columns by $\mathbb F_3$.
Let $\Lambda$ be the vector space over $\mathbb F_3$ of all assignments of a scalar to each of the $3k$ factors such that at each position of $UV$ the three scalars sum to zero.
Let the rows of a matrix be the incidence vectors of the factors on the $u+v$ positions of $UV$.
Even if two factors coincide as sequences, they correspond to distinct rows and each has its own scalar variable.
Since each factor has sum zero, the right kernel contains the $r$ vectors formed by the entries of the elements of $UV$ with respect to a basis of $G$.
These are linearly independent, since $\langle\supp(U)\rangle=G$ by $|U|=2r+1>\D(C_3^{r-1})$.
The left kernel is $\Lambda$, whence
\[
 \dim\Lambda\ge3k-(u+v-r)=4+\delta \,.
\]

For an assignment in $\Lambda$, the scalars at a position $x$ of $X_i$ are of the form $a_x+jb_x$ as $j$ runs through $\mathbb F_3$.
In fact, the values at $j=0,1$ determine $a_x,b_x$, and the third value is the negative of their sum.
Similarly, the scalars at a position $y$ of $Y_j$ are of the form $c_y+id_y$.
In sums over positions we denote the element at a position by the same letter as the position.
In column $j$ we multiply the sum of each factor by its scalar and add the resulting equalities.
Since the three scalars at each position of $Y_j$ sum to zero, we obtain $\sum_{x\mid U}(a_x+jb_x)x=0$.
Comparing columns and arguing similarly for rows we infer that
\[
 \sum_{x\mid U}b_x x=0\quad\text{and}\quad\sum_{y\mid V}d_y y=0 \,.
\]
If we multiply by the squares of the scalars and add over the whole array, then $\sum_{j\in\mathbb F_3}(a+jb)^2=-b^2$ yields
\[
 \sum_{x\mid U}b_x^2 x+\sum_{y\mid V}d_y^2 y=0 \,.
\]
Since $\sigma(U)=0$ and $\sum_{x\mid U}b_x x=0$, the three subsequences of $U$ corresponding to $b_x=0,1,-1$ have equal sums, and similarly for $V$.
The relation involving the squares shows that the two common sums are opposite, since each enters twice.
If the $b_x$ are constant, both common sums vanish, whence the $d_y$ are constant by the minimality of $V$.
The converse follows by the minimality of $U$.
Suppose now that the $b_x$ are nonconstant.
Then so are the $d_y$.
None of the six subsequences is trivial, since otherwise both common sums would vanish and $U$ would have a nontrivial proper zero-sum subsequence.
Thus the new decompositions satisfy \eqref{eq:parts}, and we may form a new array with arbitrary factorizations of the nine products.
By Lemma~\ref{lem:lengths}, the three new parts of $U$ have odd lengths.

The kernel of the linear map sending each assignment in $\Lambda$ to $(b_x)_{x\mid U}$ modulo constants has dimension three.
Suppose that $b_x=b$ and $d_y=d$ for all $x,y$.
On subtracting $jb+id$ from each scalar in entry $(i,j)$, the three scalars at each position coincide.
Let $\alpha$ be one of the resulting scalars and let $T\mid V$ consist of all positions with scalar $\alpha$.
In row $i$ the product of the factors with scalar $\alpha$ has the form $D^3T$ with $D\mid X_i$, since each position of $X_i$ with this scalar belongs to three such factors and each position of $T$ to one.
Thus $\sigma(T)=0$.
Since every factor contains a position of $V$, we have $T\ne1$, whence $T=V$.
It follows that the original scalars were $\alpha+jb+id$, and conversely all such assignments belong to the kernel.

Let $t=1+\delta$.
Since $\dim\Lambda\ge t+3$, there are $t$ assignments for which the vectors $(b_x)_{x\mid U}$ are independent modulo constants.
Associating with each position $x$ the $t$ corresponding values of $b_x$, we obtain a sequence of $u$ points in $C_3^t$.
Every nontrivial linear combination of the $t$ vectors is nonconstant and comes from an assignment in $\Lambda$.
Thus every affine hyperplane contains an odd number of the $u$ points, counted with multiplicity.
Let $m$ be the multiplicity of an arbitrary point of $C_3^t$.
Counting the points on the hyperplanes through this point, we obtain
\[
 \frac{3^t-1}{2}\equiv m\,\frac{3^t-1}{2}+(u-m)\,\frac{3^{t-1}-1}{2}\pmod2 \,.
\]
There are $(3^t-1)/2$ hyperplanes through the point, since nonzero linear forms determine the same hyperplane through it if and only if they are proportional.
A second distinct point imposes one nontrivial linear equation on the form, whence $(3^{t-1}-1)/2$ of these hyperplanes contain both points.
Since $u$ and $3^{t-1}$ are odd, $m$ is odd.
Thus every point has positive multiplicity and $3^t\le u=2r+1$.

It remains to show that $\delta\le2$.
Assume to the contrary that $\delta\ge3$.
Then $2k-3=u\ge81$, whence $k\ge42$.
For each row $i$, let $\ell_i$ be the sum of $|B|$ over all factors $AB$ with $|A|=1$ in that row.
By Lemma~\ref{lem:row} and the strict inequality in Lemma~\ref{lem:weight} with $K=k+1$, $e=3$, $w=b_i+v$, and $w'=s_i+\ell_i$, we have
\[
 b_i+v+s_i+\ell_i>b_i-s_i+\tfrac{k-5}{2}(3+s_i) \,,
 \qquad
 \ell_i>k-18+\delta+\tfrac{k-9}{2}(s_i-3) \,.
\]

Let $a$ be the number of factors $AB$ in the array with $|A|\ge2$ and $|B|=1$.
There are $3k-\sum_i s_i$ factors with $|A|\ge2$, and their parts $B$ have total length $3v-\sum_i\ell_i$.
Since each of these parts $B$ apart from the $a$ singletons has length at least two, we obtain
\[
 a\ge2\Big(3k-\sum_i s_i\Big)-3v+\sum_i\ell_i
 >3k-63+6\delta+\tfrac{k-13}{2}\sum_i(s_i-3)\ge3k-63+6\delta \,.
\]

We show that $a\le u$.
In a column $j$ the parts $A$ form a partition of $U$.
Suppose that a position $y$ of $Y_j$ belongs to three factors $A_1y,A_2y,A_3y$ counted by $a$.
Then $A_1A_2A_3\mid U$, $\sigma(A_1A_2A_3)=-3y=0$, and $|A_1A_2A_3|\le12<u$ by Lemma~\ref{lem:lengths}, a contradiction.
If $y$ belongs to two such factors $A_1y,A_2y$, then $D=A_1A_2$ satisfies $\sigma(D)=-2y=y$ and $4\le|D|\le8$.
For distinct such positions in this column the products $D$ are disjoint in $U$.
Since $|D|+1<k$ and $|D|-1\ge3$, at most $\delta/3$ positions of $Y_j$ are counted twice by \eqref{eq:successive}.
Summing over the three columns we obtain $a\le v+\delta=u=2k-3$.
Consequently $k<60-6\delta\le42$, a contradiction.
\end{proof}

For $u=v$ and for $r=4$ we can determine all the $m_{ij}$ from the lengths of the $X_i$.

\begin{lemma}\label{lem:entries}
If $u=v$ or $r=4$, then $m_{ij}=(|X_i|+1)/2$ for all $i,j$.
If $u=v$, then $m_{ij}=k/3$ for all $i,j$.
\end{lemma}
\begin{proof}
Let $q_i=(|X_i|+1)/2$ and let $c_j=\sum_i m_{ij}$.
By Lemma~\ref{lem:lengths}, $b_i=3q_i$, $\sum_i q_i=k$, and $\sum_i m_{i,\pi(i)}=k$ for every permutation $\pi$ of $[1,3]$.
The two permutations with $\pi(i)=j$ use entry $(i,j)$ twice and each entry $(i',j')$ with $i'\ne i$ and $j'\ne j$ once.
Thus $2k=2m_{ij}+3k-b_i-c_j+m_{ij}$, whence
\[
 q_i-m_{ij}=(k-c_j)/3=a_j\in\Z\quad\text{and}\quad \sum_j a_j=0 \,.
\]

Assume to the contrary that $a_j\ge1$ for some $j$, and let $X_i$ have minimum length.
In row $i$ the two entries apart from $(i,j)$ have altogether $2q_i+a_j=|X_i|+1+a_j$ factors.
Join two positions of $X_i$ if they belong to the same part $A$ of one of these factors.
In a connected component with $p$ positions and $f$ factors, the parts $A$ form two partitions of the $p$ positions.
Each set $A$ decreases the number of connected components by at most $|A|-1$.
Thus $p-1\le\sum(|A|-1)=2p-f$, whence $f-p\le1$.
The sum of $f-p$ over all components is $1+a_j$, and thus at least $1+a_j$ components satisfy $f=p+1$.
By Lemma~\ref{lem:row}, in each such component $p+1+\sum |B|\ge k+1$.
The parts $B$ in the two entries form a partition of $VY_j^{-1}$, whence
\[
 k(1+a_j)\le |X_i|+v-|Y_j| \,.
\]

If $u=v$, we may interchange $U$ and $V$ in Lemma~\ref{lem:lengths}.
Thus $k-3a_j=c_j=3(|Y_j|+1)/2$ and $|Y_j|=u/3-2a_j$.
Since $|X_i|\le u/3$, we obtain $k(1+a_j)\le2k-3+2a_j$, contrary to $(a_j-1)(k-2)+1>0$.
If $r=4$ and $v<u$, we obtain $12\le k(1+a_j)\le3+8-1=10$, a contradiction.
Hence all $a_j$ vanish.
For $u=v$, interchanging $U$ and $V$ now yields $m_{ij}=q_i=(|Y_j|+1)/2$ for all $i,j$, whence all entries have $k/3$ factors.
\end{proof}

\begin{lemma}\label{lem:short}
We have $r\ge4$.
If $y\mid V$ and $T\mid U$ with $\sigma(T)\in\{y,-y\}$, then $|T|\le3$ or $|T|\ge u-3$.
If $r=4$, then $|T|\le2$ or $|T|\ge u-2$.
\end{lemma}
\begin{proof}
If $r\in\{2,3\}$, then $u=v$ by Lemma~\ref{lem:gap}, whereas $3\nmid k=r+2$, contrary to Lemma~\ref{lem:entries}.
For $r=4$ we show that $|A|\le2$ in each factor $AB$.
If $v=9$, then $m_{ij}=2$ by Lemma~\ref{lem:entries}.
If $v<9$, then $3m_{ij}=b_i\le v$ by Lemma~\ref{lem:entries}, since the parts $B$ in row $i$ form a partition of $V$.
Thus $m_{ij}\le2$ for all $i,j$, and $\sum_{i,j}m_{ij}=3k=18$ implies $m_{ij}=2$.
In either case each $X_i$ has length three and is split into two nontrivial parts in each entry.

We next show that $|A|\le3$ for arbitrary $r$.
Suppose that $|A|=4$ for some factor in entry $(1,1)$, after relabeling if necessary.
Let $w$ be the sum of the weights in row one and $w'$ the sum of the weights of its singletons.
Then $s_1=5$ by \eqref{eq:row}, and
\[
 8(k+1)\le2(w+w')\le4v+20\le4(2k-3)+20=8(k+1)
\]
by \eqref{eq:row-bound}.
Thus $v=u$ and every factor in row one with $|A|\ge2$ has $|B|=1$, since $w-w'=2(b_1-s_1)$.
By Lemma~\ref{lem:entries}, every entry has $q=k/3$ factors and $|X_i|=|Y_j|=2q-1$ for all $i,j$.
By \eqref{eq:row} all other parts $A$ in row one have length at most two.
Hence in each of the entries $(1,2)$ and $(1,3)$ there are $q-1$ parts $A$ of length two and one of length one.
For the $q-1$ factors with $|A|=2$ we have $|B|=1$.
Hence the factor with $|A|=1$ satisfies $|B|=2q-1-(q-1)=q$.
Now $q\le4$ by Lemma~\ref{lem:lengths} with $U$ and $V$ interchanged, whereas $2q-1\ge4+(q-1)$ in entry $(1,1)$.
Thus $q=4$.
Interchanging rows and columns, we obtain from the parts $B$ of length four in entries $(1,2)$ and $(1,3)$ a part $A$ of length four in each of $(2,2)$ and $(2,3)$.
This contradicts \eqref{eq:row} for row two.

Finally suppose that $\sigma(T)=-y$.
Since $y\ne0$, $T$ is a proper subsequence of $U$ and hence zero-sum free.
Thus $Ty\in\A(G)$, since every nontrivial zero-sum subsequence contains $y$ and its complement has sum zero in $T$.
If $UV(Ty)^{-1}\in\A(G)$, then $|T|+1\ge v$ by the maximality of $u$, whence $|UT^{-1}|\le u-v+1\le3$ by Lemma~\ref{lem:gap}.
For $r=4$, Lemma~\ref{lem:gap} yields $u-v\le1$ and hence $|UT^{-1}|\le2$.
If $UV(Ty)^{-1}\notin\A(G)$, then $Ty$ belongs to a factorization of length $k$ by Lemma~\ref{lem:lengths}.
Using this factorization on the diagonal, with the prescribed positions of $T$ and $y$ in the factor $Ty$, we obtain $|T|\le3$, and $|T|\le2$ for $r=4$.
Passing to the complementary subsequence in $U$ proves the assertion for $\sigma(T)=y$.
\end{proof}

Let $D=\{e\in G\colon\mathsf v_e(U)=2\}$ and $U=(\prod_{e\in D}e^2)E$.
Since $U$ is a minimal zero-sum sequence of length greater than three, $\mathsf v_a(U)=1$ for all $a\mid E$.
For $g\in G$ we call a subsequence $T\mid U$ with $\sigma(T)=g$ a \emph{representation} of $g$, and a representation is called \emph{short} if $|T|\le3$.

\begin{lemma}\label{lem:local}
For every $y\mid V$ at least one of the following statements holds.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=8mm]
\item $y\in\{e,-e\}$ for some $e\in D$, or $y=h-e$ for distinct $e,h\in D$.
\item There are distinct $a,b\mid E$ and an $e\in D$ such that $b=a+e$ and $y\in\{b,-b,a-e,e-a\}$.
\item There are distinct $a,b\mid E$ and distinct $e,h\in D$ such that $b=a+e-h$ and $y\in\{a-e,e-a,b-h,h-b\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $g\in\{y,-y\}$ let $f(g)$ denote the sum of $(-1)^{|T|}$ over all short representations $T$ of $g$, evaluated in $\mathbb F_3$.
For a position $i$ of $U$ let $f_i(g)$ denote the corresponding sum restricted to the short representations containing $i$.
By Lemma~\ref{lem:short}, the representations of $y$ of length greater than three are precisely the complements in $U$ of the short representations of $-y$.
Passing to the complement reverses the sign since $u$ is odd.
A representation of $y$ of length greater than three avoids $i$ if and only if its complement contains $i$.
Thus Lemma~\ref{lem:sign} yields $f(y)-f(-y)=0$ and $f(y)-f_i(y)-f_i(-y)=1$, whence
\begin{equation}\label{eq:sign}
 f(y)=f(-y)\quad\text{and}\quad f_i(y)+f_i(-y)=f(y)-1\quad\text{for all }i\in[1,u] \,.
\end{equation}

Suppose first that $x\mid U$ for some $x\in\{y,-y\}$.
If $x\in D$, then (i) holds.
Suppose that $\mathsf v_x(U)=1$.
Every short representation of $-x$ contains $x$, since otherwise adjoining $x$ would yield a nontrivial proper zero-sum subsequence of $U$.
Let $T\mid U$ with $\sigma(T)=x$ and $2\le|T|\le3$.
By minimality, $x\nmid T$, whence $xT\mid U$ and $\sigma(xT)=-x$.
Thus $|T|=2$ by Lemma~\ref{lem:short}.
Hence the short representations of $-x$ are precisely the products $xT$ with $\sigma(T)=x$ and $|T|=2$.
If there are $p$ such pairs $T$, then $-1+p\equiv-p\pmod3$ by \eqref{eq:sign}, whence $p\equiv2\pmod3$.
Any two such pairs have a common position, since two disjoint pairs would represent $-x$ in length four.
Cancelling the common summand, we see that the elements at the other two positions are equal.
Thus all pairs coincide as sequences, say $T=gh$, where $g\ne h$ since otherwise $-x\mid U$.
Counting pairs of positions, we obtain $p=\mathsf v_g(U)\mathsf v_h(U)\in\{1,2,4\}$.
It follows that $p=2$, whence $x=a+e$ with $a\mid E$ and $e\in D$.
This proves (ii) with $b=x$.

Suppose now that neither $y$ nor $-y$ divides $U$, and let $\varphi\colon G\to G/\langle y\rangle$ be the natural homomorphism.
We call the positions of $U$ with the same value under $\varphi$ a class.
Then $0\nmid\varphi(U)$.
Since the three distinct elements of a coset of $\langle y\rangle$ have sum zero, each class contains at most two distinct elements of $U$.
Hence its size is at most four.
By minimality of $U$, the short representations of $y$ and $-y$ are precisely the subsequences of length two or three whose sum belongs to $\langle y\rangle$.
By Lemma~\ref{lem:short} and the minimality of $U$, $\varphi(U)$ has no zero-sum subsequence of length in $[4,6]$, since $u-3\ge8$ for $r\ge5$ and $u-2=7$ for $r=4$.
For $r=4$ there is none of length three either.
Hence any two short representations of elements of $\{y,-y\}$ have a common position, since otherwise their union would have length in $[4,6]$ and sum in $\langle y\rangle$.

We show that some position belongs to no short representation of $y$ or $-y$.
In $\varphi(U)$ a zero-sum subsequence of length two is an opposite pair, and one of length three consists of three equal or three distinct elements.
Consider the supports of these zero-sum subsequences.
Any two distinct supports intersect in precisely one element, since two elements of a triple determine the third and $0\nmid\varphi(U)$ excludes an opposite pair in a triple.
If three distinct supports of size three had a common element $f$, the other six elements would therefore be distinct.
One position of $\varphi(U)$ for each of them would yield a subsequence of length six with sum $-3f=0$, a contradiction.
One support of size three generates a subgroup of rank at most two, and two such supports together generate a subgroup of rank at most three.
Every further support of size three intersects the first two in distinct elements and hence lies in the same subgroup.
A support of size one or two intersecting a support of size three is contained in the subgroup generated by the latter.
If there is no support of size three, all these supports together generate a subgroup of rank at most one.
Thus the elements of $\varphi(U)$ belonging to short representations generate a subgroup of rank at most three for $r\ge5$ and of rank at most one for $r=4$.
Since $\langle\supp(U)\rangle=G$, the support of $\varphi(U)$ generates $G/\langle y\rangle$, which has rank $r-1$.
This proves the assertion.

For a position $i$ belonging to no short representation of $y$ or $-y$ we have $f_i(y)=f_i(-y)=0$.
By \eqref{eq:sign}, $f(y)=f(-y)=1$ and $f_i(y)+f_i(-y)=0$ for every $i\in[1,u]$.
We show that some class has at least three positions.
Suppose that all classes have size at most two.
If a class of size two belonged to two distinct supports, these would have only the value of this class in common.
Thus disjoint representations could be obtained by using a different position for each support, a contradiction.
If the class belongs to just one support, then for either of its positions $i$ the sum $f_i(y)+f_i(-y)$ equals the size of the opposite class or the negative of the product of the sizes of the other two classes.
Neither is zero in $\mathbb F_3$, and hence every class belonging to one of the supports has size one.
There is at most one opposite pair of classes, since two distinct opposite pairs are disjoint.
On a support of size three there is therefore an element not in an opposite pair.
Its position $i$ belongs to one or two triples and to no pair, whence $f_i(y)+f_i(-y)\in\{-1,-2\}$, a contradiction.
An opposite pair alone also contradicts $f_i(y)+f_i(-y)=0$ at either of its positions, and the absence of short representations contradicts $f(y)=1$.

It remains to consider a class of size four or three.
A class of size four consists of $e^2h^2$ with distinct $e,h\in D$.
Since $h-e\in\{y,-y\}$, we obtain (i).
A class of size three consists of $e^2a$ with $e\in D$ and $a\mid E$.
Let $z=a-e\in\{y,-y\}$.
Every other short representation of $y$ or $-y$ must intersect $e^2a$ and hence uses one position of this class.
In particular, all other classes have size at most two.
There is at most one further support, since two such supports would intersect only in the value of this class and would allow disjoint representations.
There is at least one, since the triple $e^2a$ alone contributes $-1$ at each of its positions.

Suppose that there is an opposite class, say of size $\ell\le2$.
At a position $i$ of $e$ we have $0=f_i(y)+f_i(-y)=\ell-1$ in $\mathbb F_3$, whence $\ell=1$.
For the element $b$ of the opposite class we have $e+b,a+b\in\{z,-z\}$.
Since $(a+b)-(e+b)=z$, we obtain $e+b=z$, that is, $b=a+e$.
This proves (ii).

If there is no opposite class, the further support has size three.
Let $\ell_1,\ell_2$ be the sizes of the other two classes, both at most two.
At a position $i$ of $e$ we have $0=f_i(y)+f_i(-y)=-1-\ell_1\ell_2$ in $\mathbb F_3$, whence $\ell_1\ell_2=2$.
Let $b$ be the element of the class of size one.
For every element $h$ of the class of size two we have $e+b+h,a+b+h\in\{z,-z\}$, whence $e+b+h=z$.
Thus the two positions have the same element $h$, and $b=a+e-h$.
This proves (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to exclude \eqref{eq:bad-product}.
Let $\delta=u-v$.
For each position of $V$ we choose one of the descriptions in Lemma~\ref{lem:local} and use the corresponding representation of its element $y$ in $U$.
In (i) we use $e$ itself for $y=e$, $-e=2e$ for $y=-e$, and $h-e=2e+h$ for $y=h-e$.
In (ii) we use
\begin{equation}\label{eq:one}
 b=a+e\,,\qquad -b=a+b+e\,,\qquad a-e=a+2e\,,\qquad e-a=a+b \,,
\end{equation}
and in (iii)
\begin{equation}\label{eq:two}
 a-e=b+e+h\,,\quad e-a=a+b+h\,,\quad b-h=a+e+h\,,\quad h-b=a+b+e \,.
\end{equation}
Each sum on the right uses distinct positions of $U$, since $\mathsf v_e(U)=2$ for all $e\in D$.
If some $y\mid V$ has a representation $P\mid U$ of length three, then $|P|+1=4<k$ by Lemma~\ref{lem:short}.
It follows from \eqref{eq:exchange} and Lemma~\ref{lem:gap} that in this case $\delta=2$ and $r\ge13$.

We show that the distinct unordered pairs $\{a,b\}$ in the chosen descriptions (ii) and (iii) are disjoint.
Since $u$ is odd, $\prod_{e\in D}e^2$ is a proper subsequence of $U$ and hence zero-sum free.
Thus $D$ is independent, since a nontrivial relation with entries in $\{0,1,2\}$ would yield a nontrivial zero-sum subsequence.
Suppose that $\{a,b\}$ and $\{a,c\}$ are two such pairs with $b\ne c$.
Then $\sigma(abc)=(b-a)+(c-a)$ belongs to the subgroup generated by at most four elements of $D$.
Since each of these elements has multiplicity two in $U$, we can adjoin at most two positions of each to $abc$ to obtain a zero-sum subsequence of length at most $11$.
If one pair comes from (iii), then the corresponding representation in \eqref{eq:two} has length three, whence $u\ge27$.
Otherwise the two differences involve at most two elements of $D$ and the length is at most $7<u$.
In either case we obtain a contradiction to the minimality of $U$.

Let $H=\langle D\rangle$ and let $\varphi\colon G\to G/H$ be the natural homomorphism.
For each pair we have $\varphi(a)=\varphi(b)$.
We assert that the elements $\varphi(a)$, one for each pair, are independent.
Suppose that there is a nontrivial relation with entries in $\{0,1,2\}$.
Taking the indicated number of elements from each pair, we obtain a nontrivial subsequence of $E$ with sum in $H$.
It is proper in $E$ since $|E|$ is odd and the pairs are disjoint.
Completing it to a zero-sum subsequence of $U$ with elements of $\prod_{e\in D}e^2$ contradicts the minimality of $U$.
By the independence of $D$, a difference of two distinct elements of $D$ determines the ordered pair and cannot belong to $\{\pm e\colon e\in D\}$.
Thus a pair in (ii) has a unique order with $b-a\in D$ and cannot occur in (iii).
In (iii) interchanging $a,b$ and $e,h$ preserves the four possible values of $y$.
Hence we may use the same order throughout for each pair.
By the independence of $D$ and of the elements $\varphi(a)$, there is a basis of $G$ containing $D$ and the element $a$ of each pair.

Suppose first that all the chosen representations have length at most two.
Then each element of $V$ either belongs to $\{\pm e\colon e\in D\}$ or is one of $b,a+b$ for a pair in (ii).
Since $\varphi(b)=-\varphi(a+b)$ and $\sigma(\varphi(V))=0$, the independence of the common values $\varphi(a)$ implies $\mathsf v_b(V)\equiv\mathsf v_{a+b}(V)\pmod3$ for each pair.
Both multiplicities are at most two since $V\in\A(G)$ and $v>3$.
Thus they are equal, and we may replace each pair $b(a+b)$ by its sum $a+2b=-e$.
The resulting sequence over $\{\pm e\colon e\in D\}$ is minimal zero-sum, since a nontrivial proper zero-sum subsequence would yield one of $V$.
By independence of $D$ it is an opposite pair or consists of three equal elements.
Hence $v\le6$, contrary to $v\ge2r-1\ge7$.

Suppose now that one of the chosen representations has length three.
Let $P\mid U$ be such a representation of $y\mid V$.
If (iii) is used for any position of $V$, we choose $P$ from \eqref{eq:two}.
Then $\delta=2$ and $r\ge13$.
Let $y'\mid Vy^{-1}$, possibly with $y'=y$.
If $PT\mid U$ with $\sigma(T)=y'$ and $|T|\in[2,3]$, then \eqref{eq:successive} yields $\delta\ge(|P|-1)+(|T|-1)\ge3$, a contradiction.

We show that there is a subset $J$ of at most three elements of the basis such that every element of $V$ has at most one nonzero entry apart from those in $J$.
For $P=e^2h$ in (i) let $J=\{e,h\}$, for $P$ from \eqref{eq:one} let $J=\{a,e\}$, and for $P$ from \eqref{eq:two} let $J=\{a,e,h\}$.
All values from the pair defining $P$ in (ii) or (iii) belong to $\langle J\rangle$.
In (i) it suffices to consider a difference $g-f$ with $f,g\in D$.
If neither $f$ nor $g$ belongs to $J$, then $f^2g$ is disjoint from $P$, a contradiction.
Let $\{a',b'\}$ be a pair in (ii) with $e'=b'-a'\in D$, distinct from the pair defining $P$ if $P$ comes from (ii) or (iii).
If $e'\notin J$, the corresponding representation in \eqref{eq:one} is disjoint from $P$, a contradiction.
Hence $e'\in J$ and, since $b'=a'+e'$, only $a'$ is needed in addition to the elements of $J$.
Finally, if (iii) is used, then $P$ comes from \eqref{eq:two}.
A different pair in (iii) would yield a representation disjoint from $P$, since the two pairs are disjoint and each representation in \eqref{eq:two} uses at most one of the two positions of each element of $D$.
This proves the assertion on $J$.

Let $\pi\colon G\to G/\langle J\rangle$ be the natural homomorphism.
Every nonzero element of $\pi(V)$ is a member of the induced basis or its negative.
By independence, each minimal zero-sum subsequence of $\pi(V)$ is a single zero, an opposite pair, or a sequence of three equal elements.
Let $\pi(V)=W_1\cdot \ldots \cdot W_\ell$ with $W_1,\ldots,W_\ell\in\A(G/\langle J\rangle)$.
Distributing the positions of $V$ over the factors according to their multiplicities under $\pi$, we obtain $V=V_1\cdot \ldots \cdot V_\ell$ with $\pi(V_i)=W_i$ and $|V_i|=|W_i|\le3$ for all $i\in[1,\ell]$.
Then $\sigma(V_1)\cdot \ldots \cdot\sigma(V_\ell)\in\A(\langle J\rangle)$, since any nontrivial proper zero-sum subsequence would yield one of $V$ by multiplying the corresponding $V_i$.
By Lemma~\ref{lem:sign},
\[
 25\le2r-1=v\le3\ell\le3\D(\langle J\rangle)=3(2|J|+1)\le21 \,,
\]
a contradiction.
Thus $\daleth(G)\le r+1$, and the assertion follows by Lemma~\ref{lem:transfer} and the construction in Section~\ref{sec:intro}.
\end{proof}

For a finite abelian group $G$, Cziszter, Domokos, and Geroldinger \cite[Proposition~4.7 of the preprint arXiv:1505.06059]{Cz-Do-Ge16a} described the minimal monomial generators of a ring of invariants in terms of minimal zero-sum sequences over the character group $\widehat G$.
For $G=C_3^r$ we obtain the following bound for the ideal of relations.

\begin{corollary}\label{cor:invariants}
Let $G=C_3^r$ with $r\ge2$, let $V$ be a finite-dimensional complex $G$-module, and let $x_1,\ldots,x_n$ be a basis of $V^*$ consisting of eigenvectors for $G$.
Let $m_1,\ldots,m_s$ be the minimal monomial generators of $\mathbb C[V]^G$ as a $\mathbb C$-algebra.
Then the kernel of the $\mathbb C$-algebra homomorphism $\varphi\colon\mathbb C[Y_1,\ldots,Y_s]\to\mathbb C[V]^G$, $Y_i\mapsto m_i$, is generated by binomials of total degree at most $r+1$, where $\deg Y_i=1$ for all $i\in[1,s]$.
The bound is best possible for every $r\ge2$.
\end{corollary}
\begin{proof}
For $i\in[1,n]$, let $\chi_i\in\widehat G$ be the character such that $g x_i=\chi_i(g)x_i$ for all $g\in G$.
Let $G_0=\{\chi_1,\ldots,\chi_n\}$.
In additive notation for $\widehat G$, a monomial $x_1^{a_1}\cdot \ldots \cdot x_n^{a_n}$ is $G$-invariant if and only if $\sum_{i=1}^n a_i\chi_i=0$.
Let $H$ denote the monoid of $G$-invariant monomials.
Since the monomials form a basis of $\mathbb C[V]$ consisting of eigenvectors for $G$, we have $\mathbb C[V]^G=\mathbb C[H]$ and $m_1,\ldots,m_s$ are the irreducible elements of $H$.
Every factorization of $S\in\B(G_0)$ in $\B(\widehat G)$ is a factorization in $\B(G_0)$, whence $\mathsf c(\B(G_0))\le\mathsf c(\widehat G)$.
Since $\widehat G\cong C_3^r$, Lemma~\ref{lem:relations} and Theorem~\ref{thm:main} imply that
\[
 \mathsf c(H)\le\max\{2,\mathsf c(\B(G_0))\}\le\mathsf c(\widehat G)=r+1 \,.
\]
The assertion on $\ker\varphi$ follows by Lemma~\ref{lem:relations}.

For the optimality of the bound, let $(e_1,\ldots,e_r)$ be a basis of $\widehat G$ and let $V^*$ have a basis $x_1,\ldots,x_{r+1}$ with characters $e_1,\ldots,e_r,-(e_1+\ldots+e_r)$.
Then $x_1^{a_1}\cdot \ldots \cdot x_{r+1}^{a_{r+1}}$ is $G$-invariant if and only if $a_1\equiv\ldots\equiv a_{r+1}\pmod3$.
Hence the minimal monomial generators are $x_1^3,\ldots,x_{r+1}^3$ and $x_1\cdot \ldots \cdot x_{r+1}$.
Denoting the corresponding indeterminates by $Y_1,\ldots,Y_{r+1}$ and $Z$, we obtain
\[
 \ker\varphi=(Z^3-Y_1\cdot \ldots \cdot Y_{r+1}) \,.
\]
Indeed, division by $Z^3-Y_1\cdot \ldots \cdot Y_{r+1}$ yields a remainder of degree at most two in $Z$.
For $j\in[0,2]$ we have $\varphi(Y_1^{b_1}\cdot \ldots \cdot Y_{r+1}^{b_{r+1}}Z^j)=x_1^{3b_1+j}\cdot \ldots \cdot x_{r+1}^{3b_{r+1}+j}$, and the exponents on the right determine $j$ and all $b_i$.
Hence a polynomial in $\ker\varphi$ has remainder zero.
Thus every nonzero element of $\ker\varphi$ has total degree at least $r+1$.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}